\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.02in,textheight=8.56in,centering,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\definecolor{ink}{RGB}{20,58,88}
\definecolor{accent}{RGB}{3,89,100}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The leading constant for bounded-width SAT compression},pdfauthor={David Ganz}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\coNP}{\mathsf{coNP}}
\newcommand{\AM}{\mathsf{AM}}
\newcommand{\coAM}{\mathsf{coAM}}
\newcommand{\PH}{\mathsf{PH}}

\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\bits}{\{0,1\}}

\newcommand{\collapse}{\PH=\AM=\Sigma_2^p=\Pi_2^p}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em#1}}
\title{\vspace{-2.3em}\color{ink}\bfseries\LARGE The leading constant for\\bounded-width SAT compression}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\vspace{-1.6em}
\begin{abstract}
For every fixed $d\ge 3$, one bit per unordered $d$-tuple of distinct variables is the optimal leading cost of deterministic one-message compression of $d$-CNF satisfiability, assuming $\mathsf{NP}\ne\mathsf{coNP}$. More precisely, on $N$ variables we give an unconditional polynomial-time encoding in $(1+o(1))\binom{N}{d}$ bits from which a polynomial-time decoder recovers a formula with exactly the same satisfying assignments. A polynomial-time encoder saving any fixed fraction of $\binom{N}{d}$ bits for all sufficiently large $N$ would imply $\mathsf{NP}=\mathsf{coNP}$, even if an unrestricted decoder only has to decide satisfiability.

The upper bound uses local dictionaries of Boolean functions and polynomial interpolation. For the lower bound we encode an arbitrary table so that a circuit with a single accepted output selects the table bit equal to the answer. A collision certifies the exclusion of one possible output. We extend this argument to threshold decisions on polynomially many formulas and to bounded-rank Hitting Set. For randomized encoders with worst-case error $e<1/2$, a rate strictly below $1-H_2(e)$ by a fixed margin implies that the polynomial hierarchy equals Arthur--Merlin.
\end{abstract}

\section{One bit per support}

On three variables there are eight signed clauses using all three variables. Recording which of the eight appear, separately for each triple of an $N$-variable formula, costs $8\binom N3$ bits. We show that the leading term can be reduced to $\binom N3$. The decoder can recover the entire solution set. Under $\NP\ne\coNP$, even deciding whether that set is empty costs the same to leading order.

All logarithms are to base two. Write $[N]=\{1,\ldots,N\}$ and
\[
 D_d(N)=\binom Nd.
\]
A $d$-CNF is a conjunction of clauses of width at most $d$. Its variables are indexed by $[N]$, with unused indices allowed. We count $N$ explicitly in the input size, for instance by providing it in unary. The width $d$ is fixed throughout.

\subsection{Results and model}

An exact decision compression consists of a deterministic polynomial-time encoder $A$ and a fixed language $B$ such that
\[
 F\text{ is satisfiable}\quad\Longleftrightarrow\quad A(F)\in B.
\]
There is one outgoing binary string. The decoder has no access to $F$, and $B$ may have arbitrary complexity. Length bounds are worst-case over inputs with parameter $N$. The lower bounds even allow the decoder to know $N$ for free. An encoding of the full function has a polynomial-time decoder producing a $d$-CNF agreeing with $F$ on every assignment.

\begin{theorem}\label{thm:main}
The following bounds hold for fixed $d$.
\begin{enumerate}
\item For $d\ge 2$ there is a uniform encoding of the full function of length at most
\[
 D_d(N)+O_d\left(\frac{N^d}{(\log N)^{1/d}}\right).
\]
Every encoding recovering the function has worst-case length at least $D_d(N)$.
\item For $d\ge 3$ there is an integer $c_d>0$ with the following property. Put
\[
 K=N-\lceil c_d N^{1/(d-1)}\rceil,\qquad
 q_d(N)=\binom Kd.
\]
If an exact decision compression has fewer than $2^{q_d(N)}$ possible messages at each sufficiently large $N$, then $\NP=\coNP$.
\end{enumerate}
\end{theorem}

In particular, even variable-length strings of length at most $q_d(N)-1$ suffice for the collapse, since there are $2^{q_d(N)}-1$ such strings. We have
\[
 D_d(N)-q_d(N)=O_d\big(N^{d-1+1/(d-1)}\big).
\]
Under $\NP\ne\coNP$, the infimum over exact decision encoders of the limit superior of their worst-case length divided by $D_d(N)$ is therefore one. This quantifier allows irregular behavior on sparse sets of sizes. At width two the full-function bound still applies, while a polynomial-time satisfiability test gives a one-bit decision encoding.

Write $H_2(e)=-e\log e-(1-e)\log(1-e)$ with $0\log 0=0$. A randomized encoder may use private coins and polynomially many independent public coins shared with the decoder. Its error bound holds on each input, averaging over both kinds of coins.

\begin{theorem}\label{thm:random}
Fix $d\ge3$, $0\le e<1/2$ and $\varepsilon>0$. If a randomized polynomial-time encoder of worst-case error at most $e$ sends at most
\[
 (1-H_2(e)-\varepsilon)D_d(N)
\]
bits for all sufficiently large $N$, then $\collapse$. The implication still holds with adaptive encoder access to a fixed language in $\AM\cap\coAM$, including graph isomorphism.
\end{theorem}

This gives a sufficient condition for collapse. The positive-error result leaves a gap to the exact encoder of Theorem~\ref{thm:main}. Section~\ref{sec:extensions} gives analogues for threshold decisions on batches, Hitting Set and graphs.

\subsection{Comparison with prior work}

\paragraph{Compression lower bounds.}
Fortnow and Santhanam~\cite{FS} connected instance compression to nonuniform complexity. The distillation and cross-composition frameworks of Bodlaender, Downey, Fellows and Hermelin~\cite{BDFH} and Bodlaender, Jansen and Kratsch~\cite{BJK} use many inputs to obtain kernel bounds. Dell and van Melkebeek~\cite{DvM} proved that an $O(N^{d-\eta})$-bit protocol for $d$-CNF satisfiability, for fixed $d\ge3$ and $\eta>0$, implies $\coNP\subseteq\NP/\mathrm{poly}$. Their oracle communication model allows interaction. Our coefficient bound concerns only one message.

Fomin and Golovach~\cite[Corollary 17]{FG} obtained the deterministic exponent bound under $\NP\ne\coNP$. For example, that corollary alone leaves room for $N^d/\log N$ bits. Theorem~\ref{thm:main} rules out even $(1-\varepsilon)D_d(N)$ for any fixed $\varepsilon>0$ under the same assumption. We use their method of certifying safe parity restrictions. Section~\ref{sec:exclusion} identifies the changes that let a single missing label suffice. Their Corollary~16 for Hitting Set uses the solution size as parameter. Our application uses the size of the ground set.

\paragraph{Counting and representation.}
Bollob\'as, Brightwell and Leader~\cite{BBL} studied the number of functions definable by bounded-width formulas. Allen~\cite{Allen} and Ilinca and Kahn~\cite{IK} obtained sharp asymptotics at widths two and three. We use the general enumeration theorem of Balogh, Dong, Lidick\'y, Mani and Zhao~\cite[Theorem 1.1]{BDLMZ}. An index in a list of all functions gives an information bound without a polynomial-time procedure for computing that index. We use the theorem on much smaller variable sets.

A different measure counts how many input constraints one needs to retain. For signed clauses, irredundancy amounts to asking that each falsifying subcube contain a point outside the other subcubes, as in the extremal problem discussed by Ellis~\cite{Ellis}. For constraint sparsification and the distinction between bit length and constraint count see Jansen and Pieterse~\cite{JP}, Chen, Jansen and Pieterse~\cite{CJP}, and the work of Sharma and Velusamy~\cite{SV} on non-redundancy. Our decoder may replace all clauses on a small block by an equivalent representative.

\paragraph{Randomized compression.}
Drucker~\cite{Drucker} used information theory to analyze randomized compression, including applications to bounded-width formulas. Dell~\cite{Dell} developed a streamlined argument for relaxed compression. In our construction the independent bits belong to a table inside one instance. The familiar rate $1-H_2(e)$ also occurs in random access coding~\cite{Nayak}. Here the decoder need only read one bit selected implicitly by a circuit. The proof uses the low information of a different, existentially chosen position to certify an exclusion.

\subsection{How a collision yields a proof of unsatisfiability}

Let $C$ be a small circuit that can reject a witness or output an address in $[q]$. For each table $X\in\bits^q$ we construct a formula that is satisfiable precisely when some witness produces an address $i$ with $X_i=1$. Suppose the encoder has fewer than $2^q$ messages. Two tables with the same message must differ at some $i$. Those two tables and that index certify that the set of addresses attained by $C$ cannot be exactly $\{i\}$.

There is a quantifier problem. On an empty range we can certify at least one label, with no control over which one. On a singleton range we can forbid just the unique attained label. To turn these tests into an unsatisfiability certificate, we shrink the assignment space using parity equations. On an empty instance, averaging over cosets produces a certifiable step. On a large solution set, a step deleting every solution forces many small circuits to name exactly the forbidden label. A separate test handles small solution sets. Crucially, many witnesses for a circuit are harmless when they all give the same address.

\section{Encoding the full Boolean function}\label{sec:upper}

After deleting tautologies and repeated literals, store all clauses of width less than $d$ by incidence bits in a fixed order. This includes the possible empty clause and costs $O_d(N^{d-1})$ bits. We give the code for the remaining clauses.

\subsection{Local dictionaries}

For $k\ge d$, form the list of distinct truth tables of conjunctions of signed clauses, each on exactly $d$ distinct variables out of $k$. Keep the empty conjunction as well. Sort the tables lexicographically and associate to each the first representing clause set in a fixed enumeration. The number $M_d(k)$ of tables satisfies
\[
 M_d(k)=(1+o(1))\,2^{\binom kd+k}\qquad(k\to\infty)
\]
by~\cite[Theorem 1.1]{BDLMZ}. Complementation converts their DNF convention to the CNF convention here. In particular an index requires at most $\binom kd+k+O_d(1)$ bits.

Take $k$ largest with $2^{k^d}\le N$, treating the finite range $k<d$ directly. Enumerating all $2^{2^d\binom kd}$ clause sets, evaluating each on $2^k$ inputs and sorting the resulting tables all take polynomial time in $N$. Both encoder and decoder build this dictionary and use exactly $\lceil\log M_d(k)\rceil$ bits per index. No convergence estimate for the enumeration theorem is needed by either algorithm.

\subsection{Covering the supports}

Divide $[N]$ into $k$ groups as evenly as possible and pad each group to the same size $m$, where $m$ is the least integer at least $\lceil N/k\rceil$ congruent to $1$ modulo $k!$. The added indices are dummy variables. We have
\[
 km=N+O(kk!)=N+N^{o(1)}
\]
in the sense that the excess is $O(kk!)$, since $k\log k=o(\log N)$ for $d\ge2$.

Index the groups by $0,\ldots,k-1$ and the positions within a group by $\mathbb Z/m\mathbb Z$. For each coefficient vector of a polynomial $P$ of degree less than $d$ over this ring, take the block of $k$ positions
\[
 (j,P(j)),\qquad 0\le j<k.
\]
A support using $d$ different groups belongs to exactly one block. Indeed the Vandermonde determinant for the corresponding group indices is a product of differences which are units modulo $m$, by the choice of $m$. Thus interpolation has a unique solution. Enumerating all $m^d$ blocks and their supports suffices to implement the construction.

In coefficient order, store the index of the conjunction of the clauses whose support lies in each block. The total cost is at most
\[
 m^d\left(\binom kd+k+O_d(1)\right)
 \le \binom{km}{d}+O_d(N^d/k^{d-1}).
\]
Here $m^d\binom kd$ counts exactly the supports meeting $d$ groups. At most
\[
 k\binom m2\binom{km}{d-2}=O_d(N^d/k)
\]
supports use a group twice. For each of these store $2^d$ incidence bits. Finally, $\binom{km}{d}-\binom Nd=O_d(N^{d-1}kk!)$. Including a self-delimiting header for $N$ gives the asserted length.

The decoder takes the conjunction of the stored short and exceptional clauses and the dictionary representatives, substituting zero for every dummy variable. Each block representative agrees with the original block function on all $2^k$ assignments. Thus any occurrence of a dummy variable in a representative is immaterial. The decoded formula agrees with the original on all $N$-bit inputs. The code length itself grows at least linearly in $N$ for large $N$, so the decoder also runs in polynomial time in its input length. It can reject malformed headers exceeding a polynomial bound in that length.

For the lower bound, take arbitrary subsets of the all-negative clauses of width $d$. On the assignment with true set $S$ of size $d$, the value tells whether the clause supported on $S$ is absent. These $2^{D_d(N)}$ functions require distinct strings. There are fewer strings of length less than $D_d(N)$. This proves part~1 of Theorem~\ref{thm:main}.

\section{Certifying a missing label}\label{sec:exclusion}

Fix a constant $\alpha>0$ and a positive integer $q=q(N)$ polynomially bounded and computable in polynomial time on input $1^N$. An \emph{address circuit} $C$ has description length at most $N^\alpha$, with an explicit list of input bits, bounded fan-in gates and a designated acceptance bit. On an accepted witness its other output bits specify a label in $[q]$. We treat an out-of-range value as rejection. Denote the set of labels obtained on all accepted witnesses by $L(C)$.

\begin{definition}\label{def:ex}
An exclusion test takes $(1^N,C,i)$ with $i\in[q]$. Its two obligations, for all sufficiently large $N$, are as follows.
\begin{enumerate}
\item If $L(C)=\varnothing$, at least one label $i$ admits an accepting certificate.
\item If $L(C)=\{i\}$, no certificate for $i$ is accepted.
\end{enumerate}
The checker runs in deterministic polynomial time with polynomial certificate length. In a public-coin test, Arthur supplies independent uniform bits and Merlin replies after seeing them. In the first case some fixed $i$ must have acceptance probability at least $2/3$, and in the second case the indicated $i$ must have acceptance probability at most $1/3$. Probabilities refer to existence of an accepting reply.
\end{definition}

There is no condition on other pairs. In particular, the checker may behave arbitrarily on a circuit attaining two different addresses.

\begin{theorem}\label{thm:exclude}
For any $\alpha$ and $q$ as above, existence of the certificate test is equivalent to $\NP=\coNP$. Existence of the public-coin test is equivalent to $\coNP\subseteq\AM$.
\end{theorem}

The reverse implications use a test of emptiness, ignoring $i$. Emptiness is in $\coNP$ since one accepted witness proves nonemptiness. We prove the forward implications by giving a procedure for circuit unsatisfiability. Throughout the construction a request is a pair $(C,i)$ for the same $N$. Call it \emph{good} when it has an accepting certificate, or acceptance probability at least $2/3$ in the public-coin case. Call a request \emph{forbidden} when $L(C)=\{i\}$.

We first describe an outer deterministic verifier. Besides elementary checks, it issues a list of requests determined by the proposed outer certificate. If the input circuit is unsatisfiable, there will be an outer certificate passing the checks and making only good requests. On a satisfiable circuit, every outer certificate passing the checks will make at least one forbidden request. Section~\ref{sec:uniform} implements these requirements with actual replies.

The argument builds on the pruning and coset methods in Fomin and Golovach~\cite[Sections 4 and 5]{FG}. We must cope with only one guaranteed good label in an empty circuit. This leads to a projection failure probability of order $1/q$, and to a circuit whose witnesses specify a basis of projected solutions.

\subsection{A circuit with at most one solution}\label{sec:unique}

Let $F$ have $n$ input bits. When $q=1$, use $F$ itself as the acceptance predicate of a circuit with the sole output label $1$ and request exclusion of that label. This works for any number of solutions, so assume $q\ge2$. Put $k=\lceil\log q\rceil$ and $W=2^k$. Map $k$-bit strings to $[q]$ by reading the corresponding integer modulo $q$ and adding one. Denote this surjection by $\lambda$.

For a circuit $F$ with at most one solution, start with the empty prefix and extend each retained prefix by both possible next bits at each depth. Whenever the list has at least $8q^2$ distinct prefixes, take a binary affine map $A$ from prefixes at that depth to $k$ bits, supplied in the certificate. Check by enumeration of the current list that $\lambda A$ hits every label. Form the address circuit on full assignments $x$ which rejects if $F(x)=0$ and otherwise outputs $\lambda A$ of the current prefix of $x$. The certificate names a label $i$. Request exclusion of $i$ for this circuit and delete every prefix mapping to $i$. Repeat until the list has fewer than $8q^2$ prefixes. At full depth check directly that no retained assignment satisfies $F$.

The required map always exists. A uniform binary matrix and independent uniform offset give pairwise independent uniform images of distinct prefixes. Indeed the image of their nonzero difference under the matrix is uniform, while the offset makes the first image uniform independently of the difference. For each label its probability at a single prefix is at least $1/W\ge1/(2q)$. Its count on the list has mean at least $4q$ and variance at most the mean. By Chebyshev's inequality, the probability of missing any label is at most $q/(4q)$. This use of small families of maps is related to universal hashing~\cite{CW}.

Every deletion removes a prefix. Immediately after an extension there are fewer than $16q^2$ prefixes. The verifier can therefore store the list and make polynomially many checks. No list appears inside an address circuit. When $F$ is unsatisfiable every request circuit is empty, so a good label can always be chosen. When $F$ has exactly one solution, deleting its prefix would entail a forbidden request. Otherwise the final direct check detects it. We will use this procedure on many circuits, with a soundness guarantee needed only for one of them.

\subsection{Projections of a large set}

View the input strings as the vector space $\F_2^n$. Set $R=32W^2$.
\begin{lemma}\label{lem:hash}
For $n\ge k$ there is a list of linear maps $H:\F_2^n\to\F_2^k$ constructible in time polynomial in $n+q$, each having the identity as its first $k$ columns, such that for every set $X\subseteq\F_2^n$ of size at least $R$,
\[
 \Pr_H\!\left[\operatorname{span}H(X)\ne\F_2^k\right]\le \frac1{16W}.
\]
The probability is uniform over list indices.
\end{lemma}
\begin{proof}
Let $P$ be the least power of two at least $32nW^2$. In the field $\F_P$ use a binary basis and the projection $\pi$ to the first $k$ coordinates. For a bit string $z$ write $p_z(T)=\sum_{j=1}^{|z|}z_jT^{j-1}$. With $x=(u,z)$ and $|u|=k$, take all maps
\[
 H_{a,c}(u,z)=u+\pi(c\,p_z(a)),\qquad a,c\in\F_P.
\]
They are binary linear. The fields in this proof can be constructed uniformly by finding an irreducible binary polynomial of the specified degree by exhaustive trial division. This takes time polynomial in the field order.

For distinct inputs with equal tails there is no collision. Otherwise the difference polynomial vanishes with probability at most $n/P$ over $a$. At a nonzero value multiplication by uniform $c$ is uniform, so the collision probability is at most $1/W+n/P$. If $M=|X|$ and $D_H$ counts ordered collisions in $X$ including the diagonal, then
\[
 \E D_H\le M+M^2(1/W+n/P)
 \le \left(1+\frac1{16W}\right)\frac{M^2}{W}.
\]
Cauchy--Schwarz gives $D_H\ge M^2/W$ for every $H$. Failure to span gives at most $W/2$ images and doubles that lower bound. Comparing with the expectation proves the result.
\end{proof}

\subsection{Parity restrictions}

Return to an arbitrary $F$. Maintain a circuit $\tau$ equal to $F$ with $j$ independent linear conditions $\ell_a\cdot x=1$ added, starting with $j=0$. Let $X$ be its current set of solutions. The verifier does not know its size. While $n-j>k$ it performs both checks below.

\paragraph{Protecting small sets.}
Take a binary extension field of size the least power of two strictly greater than $nR^2$. For every pair $a,b$ in that field, run the procedure of Section~\ref{sec:unique} on the circuit
\[
 \tau(x)\ \land\ [p_x(a)=b].
\]
If $1\le |X|\le R$, some evaluation at $a$ is injective on $X$, since the union of the root sets of pairwise differences has size at most $n\binom R2$. For this $a$, some $b$ gives exactly one solution. Consequently a passing certificate must make a forbidden request or fail a direct check. When $X$ is empty all these circuits are empty. This deterministic enumeration is used only on the small-set branch of the analysis. For the broader isolation method see Valiant and Vazirani~\cite{VV}.

\paragraph{Protecting large sets.}
The certificate proposes a vector $\ell$ outside the span of the previous coefficient vectors, verified by linear algebra. For each $H$ in Lemma~\ref{lem:hash} write
\[
 \ell=r+H^\top a_*,\qquad r_1=\cdots=r_k=0.
\]
This is unique since $H$ starts with an identity block. In particular $r$ is constant on the whole coset of the row space of $H$ containing $\ell$.

Construct a circuit $C_{\tau,H,r}$ which takes $k$ strings $x_1,\ldots,x_k$ of length $n$ and checks that they all satisfy $\tau$ and that $Hx_1,\ldots,Hx_k$ are a basis. It rejects if either check fails. Otherwise it solves for the unique $a\in\F_2^k$ satisfying
\begin{equation}\label{eq:basis}
 a\cdot Hx_b=r\cdot x_b\qquad (1\le b\le k)
\end{equation}
and returns $\lambda(a)$. The verifier uses a prescribed description depending only on $\tau,H,r$. In particular the circuit does not contain $a_*$.

The certificate must supply a subset of at least a $1/(2W)$ fraction of the list indices. The verifier checks distinctness of indices and, for each selected index, requests exclusion of $\lambda(a_*)$ for $C_{\tau,H,r}$. It then imposes $\ell\cdot x=1$ and continues.

\begin{lemma}\label{lem:coset}
If $X$ is empty there is an independent next vector with a sufficient fraction of good requests. If $|X|\ge R$ and the proposed new equation would delete every solution, any allowed choice of the subset contains a forbidden request.
\end{lemma}
\begin{proof}
In the empty case fix $H$ and partition the coefficient vectors into cosets of its row space. Each coset uses one empty circuit. It has a good label, and as $\ell$ ranges over the coset, $a_*$ takes every value once. Hence at least one of its $W$ vectors requests a good label. Over all vectors and indices the good fraction is at least $1/W$. The old span occupies the fraction $2^{j-n}\le1/(2W)$ of vectors. Removing it leaves at least a $1/(2W)$ fraction of all pairs good and independent. Some independent vector works for the required fraction of indices.

In the large case deletion of all solutions means $\ell\cdot x=0$ for all $x\in X$. Thus $r\cdot x=a_*\cdot Hx$ throughout $X$. Whenever $H(X)$ spans, the circuit has an accepted witness and every accepted witness gives $a=a_*$ by~\eqref{eq:basis}. Its range is precisely $\{\lambda(a_*)\}$. At most a $1/(16W)$ fraction of indices fail to span, too few to comprise the required subset.
\end{proof}

Once $n-j\le k$, enumerate the solutions of the independent linear equations and reject if any satisfies $F$. There are at most $W$ candidates. This includes the case $n\le k$ at the start. When $F$ is empty, the two checks and Lemma~\ref{lem:coset} give a passing sequence with only good requests. If $F$ has a solution and the last enumeration finds none, consider the first equation eliminating every remaining solution. The small-set check or Lemma~\ref{lem:coset} forces a forbidden request in any sequence that passes the elementary checks.

\subsection{Uniformity and public randomness}\label{sec:uniform}

Let $s$ be the description length of $F$, so $n\le s$. Take $N=s^D$ with a sufficiently large fixed integer $D$. Since $q$ is polynomially bounded in $N$, the binary descriptions of field elements and labels have length $O(\log(s+N))$. Each address circuit has description length at most a fixed polynomial in $s+\log N$. It needs only copies of the original circuit with at most $n$ linear restrictions, a single field evaluation and affine prefix map in the small case, or $k$ copies with a basis check and a linear system in the large case. Elementary Boolean circuits for these operations can be generated by unrolling polynomial-time bit algorithms. The value of $q$ and field data can be computed outside the circuit and inserted as constants. The polynomial bound on the description is independent of the padding power $D$. Thus $D$ can be chosen so that every request meets the $N^\alpha$ bound for large $s$.

All lists of field elements, prefixes and requests have length polynomial in $s+N$. They are processed by the outer verifier. In the certificate case it suffices to include and check a proof per request. Finitely many small lengths can be handled by direct exhaustive search.

For public coins, take a polynomial upper bound on the number of request slots. At each slot amplify the test by independent repetition and majority to error at most $1/(10B)$ on good and forbidden pairs, where $B$ bounds the number of slots times the number of possible pairs per slot. We can use a bound with $\log B$ polynomial in $N$ by counting descriptions. The optimal success indicators in independent trials are independent, since a reply can include a witness for every successful trial. Thus polynomial repetition suffices. Pad coin and reply lengths to common bounds within a slot. A union bound over all pairs and slots shows that with probability at least $9/10$ every good pair can be certified and every forbidden pair is impossible in every slot. This event permits Merlin to choose the entire sequence after seeing the coins. The preceding completeness and soundness arguments then give an $\AM$ test for circuit unsatisfiability. This proves Theorem~\ref{thm:exclude}.

\section{Encoding an addressed table}\label{sec:address}

For a decision problem with size parameter $N$, suppose a uniform polynomial-time construction takes $1^N$, an address circuit $C$ and a binary table $X$ of length $q=q(N)$ to an instance $I(C,X)$ of parameter $N$. Require that
\begin{equation}\label{eq:address}
 L(C)=\{i\}\quad\Longrightarrow\quad
 \text{the answer to } I(C,X)\text{ is }X_i.
\end{equation}
The parameter and the addressing convention are fixed before reading $X$. We require this for every address circuit of size at most $N^\alpha$ and every table, for all sufficiently large $N$.

\begin{lemma}\label{lem:collision}
Under~\eqref{eq:address}, exact deterministic compression with fewer than $2^q$ messages per sufficiently large $N$ implies $\NP=\coNP$.
\end{lemma}
\begin{proof}
For the pair $(C,i)$ ask for two tables $X,X'$ differing at $i$ with identical messages. The verifier constructs the two instances and runs the encoder. For any fixed $C$ some collision exists, hence some $i$ can be certified when the range is empty. If $L(C)=\{i\}$, the two correct answers would differ by~\eqref{eq:address}. A fixed decoder cannot give different answers to the same message. This is the test in Definition~\ref{def:ex}, so Theorem~\ref{thm:exclude} applies.
\end{proof}

\begin{proposition}\label{prop:formula}
For fixed $d\ge3$, property~\eqref{eq:address} holds for $d$-CNF satisfiability with $q=q_d(N)$ as in Theorem~\ref{thm:main} and $\alpha=1/(4d)$.
\end{proposition}
\begin{proof}
Reserve $K$ variables $x_1,\ldots,x_K$ for the table. Order the $d$-subsets of $[K]$ by largest element and recursively by the same rule on what remains. Given a valid index, a circuit of size polynomial in $\log N$ recovers the subset. Indeed there are $\binom ud$ sets with largest element at most $u$. Locate the maximum by binary search, subtract the earlier count and repeat with $d-1$. Arithmetic on these fixed-degree binomial coefficients uses $O_d(\log N)$-bit integers.

Feed an arbitrary witness to $C$, require acceptance and decode its label into the increasing tuple $(u_1,\ldots,u_d)$ of the selected subset $S$. Translate the gates into width-three CNF using one new variable per gate. For example $z=a\land b$ uses
\[
 (\neg a\lor\neg b\lor z),\qquad(a\lor\neg z),\qquad(b\lor\neg z).
\]
Negation uses two binary clauses, and unit clauses impose constants and acceptance. These equations force exactly the computed gate values at any witness.

For each $u_j$ split its binary expansion of length $\lceil\log(K+1)\rceil$ into $d-1$ chunks with lengths differing by at most one. For a chunk of length $a$ compute every value indicator using a binary tree of prefix conjunctions. This uses $O(2^a)$ gates since each child extends its parent by one literal. For each $v\in[K]$ let $e_{j,b,v}$ be the indicator that chunk $b$ of $u_j$ equals chunk $b$ of $v$. Add the clauses
\[
 \neg e_{j,1,v}\lor\cdots\lor\neg e_{j,d-1,v}\lor x_v
 \qquad (j\in[d],\ v\in[K]).
\]
For every $d$-subset $T$ with table bit zero add the clause
\[
 \bigvee_{v\in T}\neg x_v.
\]
Any accepted witness forces $x_v=1$ for all $v\in S$. Hence satisfiability requires $X_S=1$. Conversely, for a witness selecting $S$ with $X_S=1$, set precisely the variables in $S$ to one among the $K$ data variables. Every forbidden $T$ differs from $S$ and has the same size, so its clause is satisfied.

The indicator trees cost $O_d(N^{1/(d-1)})$ variables. The witnesses, gates of $C$ and arithmetic for the subset cost $O_d(N^{1/(4d)}+(\log N)^{O_d(1)})$ more. Choose $c_d$ large enough to fit everything, declaring unused variables to reach $N$. This choice is uniform in $K\le N$. Computing $K$ takes just integer root arithmetic. The table clauses cost no auxiliary variables. We have obtained satisfiability exactly when some accepted witness names a one, proving~\eqref{eq:address}.
\end{proof}

For instance, at width three a pair of half-address indicators implies $x_v$ in a single ternary clause. Only $O(\sqrt N)$ auxiliary variables are needed to select a triple among the $K$ data variables. Lemma~\ref{lem:collision} and Proposition~\ref{prop:formula} prove part~2 of Theorem~\ref{thm:main}.

\section{Positive error and public coins}\label{sec:random}

We prove a quantitative version of Theorem~\ref{thm:random} for any construction satisfying~\eqref{eq:address}. Entropy and mutual information are in bits. The target decision may be an arbitrary fixed function of the message, $N$ and the public coins.

\begin{theorem}\label{thm:information}
Suppose~\eqref{eq:address} holds. Assume a randomized polynomial-time encoder uses $m=m(N)$ bits, with error at most $e<1/2$ on every constructed input with singleton range. Suppose that for some $\gamma=\gamma(N)>0$ bounded below by an inverse polynomial,
\begin{equation}\label{eq:rate}
 m/q\le 1-H_2(e)-\gamma
\end{equation}
for all sufficiently large $N$. Assume $m$ and the rational gap $\gamma$ are polynomial-time computable from $1^N$. The encoder may use a fixed total oracle in $\AM\cap\coAM$. Then $\collapse$.
\end{theorem}

For variable-length messages of length at most $m$, one can represent all possible strings by $m+1$ bits. The theorem applies with this extra bit charged. The actual value of $e$ will play no computational role.

\subsection{A position carrying little information}

Fix the address circuit $C$. Take $X$ uniform on $\bits^q$ and independent public coins $U$. With fresh private coins, run the encoder on $I(C,X)$ to obtain $Z$. Write $V=(U,Z)$. Independence of the table bits and subadditivity of conditional entropy give
\begin{equation}\label{eq:info}
 \sum_{i=1}^q I(X_i;V)\le I(X;V)=I(X;Z\mid U)\le H(Z\mid U)\le m.
\end{equation}
Consequently there is an $i$ with $I(X_i;V)\le m/q$, in particular if the circuit has empty range. On the other hand, when $L(C)=\{i\}$ the decoder predicts $X_i$ from $V$ with average error at most $e$. Given $V$ and its error bit one recovers $X_i$. Thus
\[
 I(X_i;V)=1-H(X_i\mid V)\ge 1-H_2(e)\ge m/q+\gamma.
\]
This argument needs no method for evaluating the decoder. We need an $\AM$ test for
\begin{equation}\label{eq:ED}
 H(X_i,V)-H(V)\ge 1-m/q
 \quad\text{against}\quad
 H(X_i,V)-H(V)\le 1-m/q-\gamma.
\end{equation}
The samplers producing the two distributions use the encoder alone.

\subsection{Testing an entropy difference}\label{sec:entropy}

Goldreich and Vadhan~\cite{GV} studied entropy difference as a complete problem for statistical zero knowledge. We give the public-coin argument explicitly to account for adaptive oracle access. The size test uses the hashing method of Goldwasser and Sipser~\cite{GS}.

\begin{lemma}\label{lem:entropy}
Given two polynomial-time samplers $A,B$ on uniform binary seeds, a rational threshold $v$ and a positive inverse-polynomial rational gap $\gamma$, there is an $\AM$ test for
\[
 H(A)-H(B)\ge v
 \quad\text{against}\quad
 H(A)-H(B)\le v-\gamma .
\]
The samplers may query a fixed total language in $\AM\cap\coAM$ adaptively. The verifier needs no such oracle.
\end{lemma}
\begin{proof}
We first allow the verifier to evaluate the samplers with their oracle. All seed and output strings use fixed polynomial lengths, by injective padding where needed.

\paragraph{A size test.}
For a set of binary strings with existential membership witnesses, distinguish size at least $2^b$ from size at most $2^{b-4}$, with $b$ a nonnegative integer. Choose a public uniform affine binary map to $b$ bits and request a member mapping to zero. If the hit count has mean $\mu$, pairwise independence gives second moment at most $\mu^2+\mu$. In the large case the probability of at least one hit is at least $\mu/(1+\mu)\ge1/2$ by Cauchy--Schwarz. In the small case it is at most $1/16$ by Markov's inequality.

\paragraph{Testing both sides of an entropy gap.}
For a sampler $A$ on $r$ bits, consider the alternatives $H(A)\le a$ and $H(A)\ge a+\eta$, where $\eta$ is inverse polynomial. It suffices to treat $0\le a<a+\eta\le r$, since otherwise at least one side is impossible. For a positive integer $s$ use $s$ independent copies and let $R=sr$. Write $D_y$ for the number of seeds of this product giving output $y$. For $y$ generated by a uniform seed,
\[
 \Pr\left[\left|\log D_y-(R-sH(A))\right|>s\eta/4\right]\le1/100
\]
when $s\ge1600r^2/\eta^2$. Indeed, $R-\log D_y$ is a sum of $s$ independent surprises $-\log\Pr[A=y_j]$, each in $[0,r]$ on the support. Apply Chebyshev's inequality. Increase $s$ so that $s\eta\ge100$, and set
\[
 l=\lfloor R-s(a+\eta/2)\rfloor.
\]
Call the outputs satisfying the displayed deviation bound typical. On typical outputs we have $D_y\ge2^{l+20}$ in the low case and $D_y\le2^{l-20}$ in the high case.

To certify low entropy, generate a public output $y$ and apply the size test with $b=l$ to its preimages, verified by evaluation of the sampler. Success probability is at least $0.99/2$ in the low case and at most $0.01+1/16$ in the high case.

To certify high entropy, first choose an independent uniform affine map $h$ from $R$ bits to $l$ bits. Consider the image of the function
\[
 z\longmapsto \big(A^{\otimes s}(z),h(z)\big).
\]
In the high case, the probability over $h$ and a uniform $z$ that another seed has the same image is at most $0.01+2^{-20}$, by the typical bound and a union bound over the other preimages. Thus for at least $0.97$ of the maps at least half the seeds have unique images. In the low case at most $2^R/100$ seeds have atypical first components. The number of typical first components is at most $2^{R-l-20}$. Each permits at most $2^l$ values of the hash, so the image size is at most $(0.01+2^{-20})2^R<2^{R-5}$ for every $h$. Apply the size test to this image with $b=R-1$, using a seed to witness membership. The high-case probability is at least $0.97/2$ and the low-case probability is at most $1/16$. In both tests independent repetitions with threshold $1/4$ give arbitrarily small inverse-exponential error with polynomially many trials for a polynomial target exponent.

\paragraph{Taking the difference.}
Use a grid of mesh $\gamma/8$ starting at zero and ending at or just above the seed length of $B$. Allow Merlin to choose a grid point $t$, certifying
\[
 H(B)\le t,\qquad H(A)\ge t+v-\gamma/8,
\]
each with a gap $\gamma/4$ toward the false side. If $H(A)-H(B)\ge v$, choose the least grid point at least $H(B)$. In the low-difference case at least one claim fails by its full gap for each $t$. Indeed, otherwise $H(B)<t+\gamma/4$ and $H(A)>t+v-3\gamma/8$, giving difference greater than $v-5\gamma/8$. Amplification and a union bound over the polynomial grid allow the choice to follow the public coins.

\paragraph{Eliminating the oracle.}
Let $p$ bound the length of any oracle query in any sampler computation. Both possible query answers have $\AM$ tests. Amplify each to error at most $2^{-p-10}$ and supply independent public tapes for each length and answer, reusing a tape for all strings of its length. The probability that any string of length at most $p$ has a wrong answer certifiable or a right answer uncertifiable is below $1/100$, by a union bound. Merlin supplies complete sampler transcripts and certificates for the indicated answers, including for sampler runs on public seeds. On the good event all certified computations are correct by induction over the queries, and all true computations have certificates. This remains so for seeds chosen after seeing the public coins. The verifier checks the consistency of each transcript without oracle calls. Taking the grid-test error below $1/10$ leaves the required $\AM$ gap.
\end{proof}

\subsection{The collapse and the scope of randomness}

Apply Lemma~\ref{lem:entropy} to~\eqref{eq:ED}. The low-information position in~\eqref{eq:info} is fixed by the distribution before any verifier coins are drawn. This gives exactly the public-coin exclusion test of Definition~\ref{def:ex}, and Theorem~\ref{thm:exclude} gives $\coNP\subseteq\AM$.

We recall the short collapse argument, following the public-coin theory of Babai and Moran~\cite{BM} and Boppana, H{\aa}stad and Zachos~\cite{BHZ}. For a $\Sigma_2^p$ predicate, amplify the $\AM$ protocol for its inner $\coNP$ predicate to error less than $2^{-b-3}$, where $b$ is the number of outer existential bits. Merlin can supply those bits and the reply simultaneously. A union bound over all $2^b$ choices gives $\Sigma_2^p\subseteq\AM$.

For the reverse containment in the second universal level, amplify an $\AM$ test so that the set $S$ of public tapes admitting a reply has density at least $1-\delta$ or at most $\delta$ in $\bits^r$, with $(r+1)\delta<1$ and $\delta\le1/2$. Repetition is possible since the error decreases exponentially as the tape length grows linearly. In the dense case any $r+1$ translates have a common point. In the sparse case the expected size of the intersection of independent random translates is at most $2^r\delta^{r+1}<1$. Thus a universal choice of translations followed by an existential choice of a common point and all replies characterizes acceptance. This proves $\AM\subseteq\Pi_2^p$. Complementation now gives equality of both second levels, and absorbing successive quantifier blocks gives $\collapse$. This proves Theorem~\ref{thm:information}.

For completeness, graph isomorphism has an ordinary permutation witness, and its complement admits the following public-coin size test. For an $n$-vertex graph $G$ form the set of pairs $(J,\sigma)$ consisting of a labelled copy $J$ of $G$ on $[n]$ and an automorphism $\sigma$ of $J$. It has $n!$ members by orbit-stabilizer and membership has a permutation witness. Two graphs of the same order give equal sets or disjoint sets according as they are isomorphic or nonisomorphic. The sixth Cartesian power of their union therefore has size $(n!)^6$ or $(2n!)^6$, respectively, where $2n!$ denotes twice $n!$. Taking $b=\lfloor\log((2n!)^6)\rfloor$ in the size test separates the two cases. Different orders are decided directly.

For fixed $e,\varepsilon$ with positive proposed rate, choose a rational rate strictly between $1-H_2(e)-\varepsilon$ and $1-H_2(e)$. Since $q_d(N)/D_d(N)\to1$, multiplying the rational rate by $q_d(N)$ and rounding up allows padding of all messages, including the extra bit for variable length, and leaves a fixed positive rational gap in~\eqref{eq:rate}. The same argument works at proposed rate zero, and negative rates are vacuous. This completes the proof of Theorem~\ref{thm:random}.

\section{Graphs, Hitting Set and batches}\label{sec:extensions}

For a hypergraph on $N$ vertices with edges of size at most $d$, Hitting Set asks whether some set of size at most a given threshold meets every edge. Its complement in the vertex set must be independent, meaning it contains no entire edge. We take size thresholds in $[0,N]$, since other thresholds are trivial.

\begin{theorem}\label{thm:batch}
For each row problem in Table~\ref{tab:problems}, let $t=t(N)\ge1$ be polynomially bounded and let $1\le a=a(N)\le t$. Assume both integers are computable in polynomial time from $1^N$. Given $t$ instances with common parameter $N$, the decision is whether at least $a$ answers are positive.
\begin{enumerate}
\item There is a deterministic compression in $(1+o(1))tD_d(N)$ bits. The decoder can recover the original decision instance in the graph and hypergraph cases and an equivalent formula on every assignment in the CNF case, separately for each row.
\item A deterministic exact compression in at most $(1-\varepsilon)tD_d(N)$ bits for any fixed $\varepsilon>0$ and all sufficiently large $N$ implies $\NP=\coNP$.
\item At worst-case error $e<1/2$, the analogous bound with coefficient $1-H_2(e)-\varepsilon$ implies $\collapse$, with the oracle access of Theorem~\ref{thm:random}.
\end{enumerate}
The lower bounds permit one joint message and require the decoder to return only the threshold decision.
\end{theorem}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Problem in one row & Width or rank & Addressable bits per row\\
\midrule
CNF satisfiability & $d\ge3$ & $D_d(N)-O_d(N^{d-1+1/(d-1)})$\\
Hitting Set & $d\ge2$ & $D_d(N)-O_d(N^{d-1+1/d})$\\
Independent Set, Clique, Vertex Cover & $d=2$ & $D_2(N)-O(N^{3/2})$\\
\bottomrule
\end{tabular}
\caption{In the last two rows $N$ counts vertices. In the first it counts variables. The right column gives the table size in the lower bound.}\label{tab:problems}
\end{table}

The upper bound follows by concatenating the full-function encodings for formulas, the incidence vectors of all possible edges of size at most $d$ for hypergraphs, or adjacency vectors for simple graphs. Thresholds add $O(t\log(N+1))$ bits. Here each input is a set of clauses or edges, ignoring order and repetitions. In the hypergraph case the incidence length is $\sum_{j=0}^d\binom Nj$.

\subsection{Selecting one edge without naming all the data vertices}

We construct an independent-set instance satisfying the stronger property used in Proposition~\ref{prop:formula}. It is positive exactly when some accepted witness selects a one. In the construction, accepting computations are enforced by selecting one literal per clause of a control formula. Extra data vertices could make up for omitted clauses. To prevent that, we add repeated consistency checks whose total size is sublinear in $N$.

Put $K=N-\lceil c'_d N^{1/d}\rceil$ for a sufficiently large fixed positive integer $c'_d$. Take data vertices $[K]$ in consecutive groups of length $J=\lceil K^{1-1/d}\rceil$, shortening the last if necessary. Let $G=\lceil K/J\rceil$. Make every $d$-subset inside one group an edge, bounding the number of data vertices in an independent set by
\[
 P=(d-1)G.
\]
The table positions are the other $d$-subsets. Write $B_0$ for their number. Include each of them as an edge exactly when its table bit is zero. We have
\[
 B_0=\binom Kd-\sum_{\text{groups }g}\binom{|g|}d
     =D_d(N)-O_d(N^{d-1+1/d}).
\]
Indeed the within-group loss is at most $GJ^d$, and replacing $N$ by $K$ costs at most $(N-K)\binom{N-1}{d-1}$.

The table positions can be decoded by circuits of size polynomial in $\log N$. Order them first by maximum. The number contained in $[u]$ is
\[
 \binom ud-\lfloor u/J\rfloor\binom Jd-\binom{u\bmod J}d.
\]
After locating the maximum $v$, order by minimum, which must precede the group containing $v$. For a cutoff $b$ before that group the count with minimum at most $b$ and maximum $v$ is $\binom{v-1}{d-1}-\binom{v-1-b}{d-1}$. Binary search thus locates the minimum. Order the remaining $d-2$ positions in the open interval as in Proposition~\ref{prop:formula}.

\paragraph{A short code.}
Use distinct binary words $w(x)$ for $x\in[K]$ of length $r=O(\log^2 N)$ with pairwise distance at least $r/4$. To obtain them, interpret the $b=\lceil\log(K+1)\rceil$ bits of $x$ as polynomial coefficients over the binary field of order $Q$, the least power of two at least $2b$. Evaluate at all $Q$ field elements. Replace each value by its $Q$ binary inner products with all binary vectors of length $\log Q$. Distinct polynomials agree at fewer than $b$ positions, and different field values disagree on half of the inner products. This gives the stated distance with $r=Q^2$. The words are computable by uniform circuits of size polynomial in $\log N$.

\paragraph{Control cliques.}
Use a width-three control formula enforcing address circuit acceptance, decoding the chosen subset $S=\{x_1,\dots,x_d\}$ in increasing order and computing all words $w(x_h)$. For each output bit $z$ of these words append the tautology $z\lor\neg z$, retaining both occurrences. Form a clique of literal occurrences for each clause and join opposite occurrences of a variable across clauses. Selecting an independent vertex per clause gives consistent literals extendible to a satisfying assignment. The tautologies expose all code bits. The number of these vertices is $o(N^{1/d})$ for address circuits of description length at most $N^{1/(4d)}$.

For each tuple $(i_1,\ldots,i_d)\in[r]^d$ add
\[
 R'=1+\left\lfloor 8^dP/r^d\right\rfloor
\]
copies of a checking clique. Its $2^d$ vertices assert the possible bit vectors $(a_1,\ldots,a_d)$ at positions $i_h$ of words $h$. Join assertions in different cliques if they prescribe different values for a common position of the same word. Join each assertion to the opposite occurrences in the corresponding tautologies. Finally, join it to data vertex $x$ if
\[
 w(x)_{i_h}\ne a_h\quad\text{for every }h\in[d].
\]
All control edges have size two. Write $M$ for the total number of clause and checking cliques, counting copies. The independent-set threshold is $M+d$.

\paragraph{Correctness.}
An accepted witness selecting a one permits one true literal per clause, the correct assertion in each checking clique and the $d$ vertices of $S$. Conversely, if an independent set has size at least $M+d$, it contains at least $d$ data vertices and misses at most $P-d$ cliques. The chosen assertions give consistent partial words, which we extend arbitrarily to binary words $v_1,\ldots,v_d$ of length $r$.

If a chosen data vertex $x$ had distance at least $r/8$ from every $v_h$, at least $(r/8)^d$ tuples would exhibit a mismatch in all $d$ positions. Every copy of each such checking clique would be missed, since a selected assertion agrees with the extended words. But $R'(r/8)^d>P$. Thus every chosen data word lies in an open ball of radius $r/8$ about some $v_h$. Each ball contains at most one codeword by the distance bound. There are at most $d$ chosen data vertices, so there are exactly $d$ and every clique is represented. In particular all tautologies and all checking cliques agree on the actual output words. These are the distinct codewords of the selected $S$. The ball argument now forces the data vertices to be precisely $S$. Independence implies that its table bit is one.

There are $2^d R'r^d=O_d(P+r^d)=O_d(N^{1/d})$ checking vertices. Choosing $c'_d$ sufficiently large allows padding to $N$ by isolated vertices, increasing the threshold by their number. Complementing the independent set gives Hitting Set. At $d=2$ the hypergraph is a simple graph, so this also gives Vertex Cover and Independent Set. Complementing its edges gives Clique.

\subsection{A threshold on many answers}

In each construction let $B_0$ count the available entries before reserving two for constants. Put $B=B_0-2$ for sufficiently large $N$, and use one address circuit with output in $[t]\times[B]$ and an arbitrary table of $tB$ bits. The circuit description is bounded by $N^{1/(4d)}$. We now specify a separate selection circuit and table for each row.

Given an accepted address $(i,s)$, row $i$ selects its own bit $s$. Each of the next $a-1$ rows in cyclic order after $i$ selects its reserved constant one and each other row selects its reserved zero. On rejection all rows reject. Row circuits simulate the original circuit and compute the routing rule with polynomially many gates in $\log N$, since $t$ is polynomially bounded. The control sizes in both constructions therefore stay within the stated budgets. In particular the number of variables or vertices is bounded per row even if the batch is large.

On a singleton range $\{(i,s)\}$ there is at least one accepted witness. All accepted witnesses select the same entry in each row. Thus exactly $a-1$ other rows are positive and the threshold answer equals $X_{i,s}$. This proves~\eqref{eq:address} with $q=tB$. All table sizes are computable in polynomial time before the address circuit is specified. Since $B/D_d(N)\to1$, Lemma~\ref{lem:collision} and Theorem~\ref{thm:information} prove the two lower bounds in Theorem~\ref{thm:batch}.

\section{Remaining precision}

At width three the deterministic decision lower bound loses $O(N^{5/2})$ bits relative to $\binom N3$, whereas the full-function encoder spends $O(N^3/(\log N)^{1/3})$ extra bits. The two losses have different causes. Selecting a triple takes auxiliary variables, while interpolation leaves supports with repeated groups. A smaller second-order gap could come from better constructions on either side.

For positive error the proof uses one coordinate with low mutual information. The decoder receives a message tailored to the address circuit, so this argument gives no reason that an encoder attaining the random access rate should exist. An upper bound below one for any fixed positive error, or a stronger consequence of successful decoding on all singleton ranges, would distinguish these possibilities.

\end{document}